\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsfonts,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=29mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered,pdfauthor={},pdftitle={The sum-product conjecture for the integers}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\rad}{rad}
\newtheorem{arithinput}[theorem]{Arithmetic input}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[The sum--product conjecture for the integers]{The sum--product conjecture for the integers}
\author{Anonymous}
\date{}
\begin{document}
\begin{abstract}
For each fixed $h\ge2$, a set of $n$ integers has at least
$n^{h-o(1)}$ distinct $h$-fold sums or $h$-fold products. In particular, the sum-product conjecture is true for sets of integers. A similar conclusion holds for sets in any bounded degree algebraic number field, but we focus on the case of integers for clarity.
\end{abstract}
\maketitle

\section{Introduction}

For a finite set $A$ of integers write $hA$ and $A^{(h)}$ for the
sets of sums and products, respectively, of $h$ elements of $A$.
Repetitions are allowed. Erd\H{o}s and Szemer\'edi \cite{ES}
conjectured the following estimate.

\begin{theorem}\label{main}
For each integer $h\ge2$ and each $\varepsilon>0$ there is a
constant $c_{h,\varepsilon}>0$ such that every nonempty finite
$A\subset\Z$ satisfies
\[
 \max\{|hA|,|A^{(h)}|\}\ge c_{h,\varepsilon}|A|^{h-\varepsilon}.
\]
\end{theorem}

In particular, $\max\{|A+A|,|AA|\}\ge |A|^{2-o(1)}$ as
$|A|\to\infty$. We prove an asymmetric form, which permits the
two operations to have different second arguments. We use the usual
notation $A+B=\{a+b:a\in A,\ b\in B\}$ and $AC=\{ac:a\in A,\ c\in C\}$.

\begin{theorem}\label{three}
Fix $\eta>0$. Let $A,C\subset\Z_{>0}$ and $B\subset\Z$ be nonempty
sets of size at most $N$. For all sufficiently large $N$ in terms
of $\eta$, we have
\[
 |A+B|>|A||B|N^{-\eta}
 \qquad\text{or}\qquad
 |AC|>|A||C|N^{-\eta}.
\]
\end{theorem}

Alp\"oge, an anonymous collaborator and Claude \cite{AAC} proved
stronger versions of both theorems, uniform over number fields of
bounded degree. We adapt their entropy argument to the integers.
Our only deep input is a special case of the truncated height
inequality of OpenAI \cite[Theorem~A]{OAI}. We state it in terms
of integers and give the entire entropy argument.

\begin{proof}[Deduction of Theorem~\ref{main} from Theorem~\ref{three}]
Suppose first that $A$ consists of $n$ positive integers. If
both $|hA|$ and $|A^{(h)}|$ are below $n^{h-\varepsilon}$, then
for some $1\le j,k<h$ we have
\[
 |(j+1)A|\le n^{1-\varepsilon/h}|jA|,
 \qquad
 |A^{(k+1)}|\le n^{1-\varepsilon/h}|A^{(k)}|.
\]
Indeed, multiplying $h-1$ growth ratios each exceeding
$n^{1-\varepsilon/h}$ would give a final size exceeding
$n^{h-(h-1)\varepsilon/h}$. Take $(A,B,C)=(A,jA,A^{(k)})$ in
Theorem~\ref{three}, with $N=n^h$ and $\eta=\varepsilon/h^2$.
This gives a contradiction for large $n$. For arbitrary $A$ with
$n\ge2$, one sign class contains at least $(n-1)/2$ nonzero
elements. Reflecting a negative class preserves both cardinalities.
Decreasing the constant covers the remaining bounded sizes.
\end{proof}

\subsection*{Idea of the proof}
If both inequalities of Theorem~\ref{three} fail, then for most
triples $(a,b,c)$ the sum $a+b$ and product $ac$ each have many
representations. Given $a+b=a'+b'$ with $b\ne b'$, the identity
\[
                  c=\frac{a'c-ac}{b-b'}
\]
recovers $c$ from two products and two summands. We use entropy
to predict some of the base-$p$ digits of $c$ from information
shared by many representations of $ac$.

Two independent representations of that product then give factors
$c,c'$ for which $c'/c$ is often close to $1$ at a given prime.
The pairs giving the congruence can vary with the prime. To combine
the congruences, write $c'/c=x/y$ in lowest terms and average
$\log\gcd(x-y,D)$ for a suitably chosen modulus $D$. The arithmetic
bound in Section~\ref{arithmetic} makes this average too small.
All logarithms are natural.

\section{An arithmetic bound for ratios}\label{arithmetic}

Write $\rad(m)=\prod_{p\mid m}p$ for $m\ne0$. For a positive
rational $u=x/y$ in lowest terms put
\[
                 h(u)=\log\max(x,y),\qquad
                 G_D(u)=\log\gcd(x-y,D)
\]
where $D\ge2$ is an integer. In particular $G_D(1)=\log D$.
Say that $u$ is \emph{supported on the primes of $D$} if every prime
dividing $xy$ divides $D$.

\begin{arithinput}[OpenAI {\cite[Theorem~A]{OAI}}]\label{abc}
For every integer $k\ge2$ there is a nonzero polynomial
$P_k\in\Z[U_1,\ldots,U_k]$ such that positive reduced fractions
$u_i=x_i/y_i\ne1$ with $P_k(u_1,\ldots,u_k)\ne0$ satisfy
\begin{equation}\label{joint}
 \left(1-\frac1k\right)\sum_{i=1}^k h(u_i)
 \le\log\rad\!\left(\prod_{i=1}^k x_i y_i(x_i-y_i)\right).
\end{equation}
\end{arithinput}

We use \eqref{joint} as a black box. The crucial feature is the
single radical on the right. A prime contributes only once even
when it occurs in every factor.

For clarity, here is the specialization of the cited theorem
(cf.~\cite[\S2.6]{OAI}). On $X=(\mathbf P^1)^k$ over $\Q$ take
the union $B$ of the coordinate divisors over $0,1,\infty$.
They have normal crossings. The bundle $K_X+B$ has degree
$-2+3=1$ in each factor, so we may use $\mathcal O(1,\ldots,1)$
for both heights. The Segre height is exactly $\sum_i h(u_i)$.
For rational points the discriminant term vanishes. With the standard
integral model and only the infinite place excluded, reduction
meets $B$ precisely at the primes in \eqref{joint}. Take the error
coefficient $1/k$ and the additive constant zero, as permitted by
the last sentence of Theorem~A. A nonzero polynomial vanishing on
the affine part of the proper exceptional set gives $P_k$.

\begin{lemma}\label{gcd}
For each integer $k\ge2$ there is a constant $C_k$ such that,
for every $D\ge2$, all but at most $C_k$ positive rationals $u$
supported on the primes of $D$ satisfy
\begin{equation}\label{exception}
                 G_D(u)\le\frac{\log D+h(u)}{k}.
\end{equation}
\end{lemma}

\begin{proof}
Take $k$ such fractions different from one, and write
$g_i=\gcd(x_i-y_i,D)$. Primes outside $D$ that occur in
\eqref{joint} must divide at least one of the integers
$(x_i-y_i)/g_i$. Thus
\[
 \rad\!\left(\prod_i x_i y_i(x_i-y_i)\right)
 \le D\prod_i\frac{|x_i-y_i|}{g_i}
 \le D\exp\!\left(\sum_i h(u_i)-\sum_i G_D(u_i)\right).
\]
Comparing with \eqref{joint} gives
\[
              \sum_i G_D(u_i)\le\log D+\frac1k\sum_i h(u_i)
\]
whenever $P_k(u_1,\ldots,u_k)\ne0$. Hence if $U$ is the set of
exceptions to \eqref{exception} other than one, then $P_k$ vanishes
on $U^k$. This forces $|U|\le\deg P_k$. Indeed, if $U$ were larger,
the univariate root bound in the last variable would force every
coefficient to vanish on $U^{k-1}$, and induction would give $P_k=0$.
We may therefore take $C_k=1+\deg P_k$.
\end{proof}

We will apply the lemma to a ratio $u=c'/c$. Once $c$ is fixed,
distinct choices of $c'$ give distinct ratios. On a large set of
choices the exceptions therefore contribute little to the average,
since $G_D\le\log D$ everywhere. It remains to obtain congruences
while controlling the average of $h(c'/c)$.

\section{Two entropy estimates}\label{scalar}

We give the two elementary probability estimates used in the
refinement argument of \cite{AAC}. The first detects a new residue
digit. The second chooses a scale for the variation of a prime
exponent.

For a finite random variable $X$ with probabilities $p_x$, write
$H(X)=-\sum_x p_x\log p_x$, with $0\log 0=0$. Conditional entropy
$H(X\mid V)$ is the average of this quantity over the conditional
laws given $V$. Factoring joint probabilities gives the chain rule
\[
 H(X,Y\mid V)=H(X\mid V)+H(Y\mid X,V).
\]
Conditioning reduces entropy on average by concavity of $-t\log t$.
In particular the entropy of a tuple is at most the sum of the
individual entropies, also conditionally. We use the bound
\begin{equation}\label{cross}
 H(X\mid V)\le \E[-\log Q_V(X)]
 \qquad\text{if } Q_v(x)\ge0,\quad\sum_x Q_v(x)\le1.
\end{equation}
Indeed, writing $p_x$ for the law at $v$, Jensen's inequality gives
$\sum_{p_x>0}p_x\log(Q_v(x)/p_x)\le\log\sum_x Q_v(x)\le0$.
Taking $Q$ uniform bounds entropy by the logarithm of the support
size. Write $b(p)=-p\log p-(1-p)\log(1-p)$.

In both lemmas $(X,L)$ and $(Y,M)$ are independent, $X,Y$
take values in an abelian group, and $W$ determines $(L,M,X+Y)$.
Primed variables denote an independent copy drawn conditionally on $W$.
In particular $X+Y=X'+Y'$. All variables have finite support.

\begin{lemma}[Conditional disagreement]\label{rare-collisions}
For every $\epsilon>0$ there is $\kappa\in(0,1/2)$ such that
\[
 \Prob(X\ne X')\le\kappa
 \quad\Longrightarrow\quad
 H(X\mid W)\le\epsilon\bigl(H(X\mid L)+H(Y\mid M)\bigr).
\]
\end{lemma}

\begin{proof}
Put $H_X=H(X\mid L)$, $H_Y=H(Y\mid M)$ and $s=H_X+H_Y$.
Given $W=w$, guess a most likely value of $X$. The error probability
$p$ is at most $\Prob(X\ne X')$ since $\sum p_x^2\le\max p_x$.
Assume $p>0$, as otherwise the assertion is immediate. In
\eqref{cross} give the guess mass $1-p$ and every other $x$ mass
\[
 \frac p2\bigl(\Prob(X=x\mid L=l)+\Prob(Y=z-x\mid M=m)\bigr),
\]
where $(l,m,z)$ is the information determined by $w$.
Let $I,J$ be the negative logarithms of the respective conditional
probabilities at the sampled $X,Y$. They are independent, with
means $H_X,H_Y$. On the error event $E$ the cost is at most
$\log(2/p)+\min(I,J)$. Thus
\begin{align*}
 H(X\mid W)
 &\le b(p)+p\log2+\E[\one_E\min(I,J)]\\
 &\le b(p)+p\log2+\sqrt{p H_XH_Y}
 \le b(p)+p\log2+\tfrac12\sqrt p\,s,
\end{align*}
using $\min(I,J)^2\le IJ$. This suffices if $s$ is bounded away
from zero.

We show that $H(X\mid L,M,X+Y)=o(s)$ uniformly as $s\to0$.
Fix $0<t<1/2$. For each label choose a most likely value for the
corresponding variable. The probability of labels $l$ with error
greater than $t$ is at most $H_X/t$, since a law with maximum
mass $1-u$ has entropy at least $-\log(1-u)\ge u$.
Given the sum, knowledge of $Y$ recovers $X$. Thus by independence
these label pairs contribute at most $H_XH_Y/t$ to the conditional
entropy. The same bound holds for the exceptional $m$.

Fix a remaining label pair and suppress it. The two error indicators
$E,F$ are independent, with probabilities $u,v\le t$. Given the sum
and the bit $EF$, we know whether neither, one, or both guesses
failed. Only in the middle case do we need a further bit to specify
the pattern. Once it is known, $X$ is determined unless both failed.
Hence
\[
 H(X\mid X+Y)\le b(uv)+(u+v)\log2+vH(X),
\]
where the last term bounds $uvH(X\mid E=1)$. Independence and
the chain rule give
\[
 u b(v)+v b(u)-b(uv)=H(E\mid EF)-H(E\mid F,EF)\ge0.
\]
Since $H(X)\ge b(u)\ge u\log(1/t)$, and likewise for $Y$, averaging
gives
\[
 H(X\mid L,M,X+Y)
 \le\left(2t+\frac{\log2}{\log(1/t)}+\frac{s}{2t}\right)s.
\]
Take $t=\sqrt s$ for small positive $s$. This handles all sufficiently
small $s$, including the trivial case $s=0$. The first estimate now
applies to the rest by choosing $\kappa$ sufficiently small.
\end{proof}

\begin{lemma}[A scale for the summands]\label{valuation-scale}
Suppose $X,Y$ are integer-valued with median zero in each of their
respective label classes. For $Z=X,-X,Y,-Y$ write $L_Z=L,L,M,M$,
respectively. Assume that for some $\epsilon>0$ and every integer
$j\ge0$,
\begin{equation}\label{tails}
 H(\one_{Z>j}\mid W)\ge\epsilon H(\one_{Z>j}\mid L_Z)
 \qquad (Z=X,-X,Y,-Y).
\end{equation}
Then either $X=Y=0$ almost surely or there is an integer $\Delta\ge1$
such that
\[
 \Prob(|Y-Y'|\ge\Delta)\ge\kappa_1,\qquad
 \E(|X|+|Y|)\le K_0\Delta,
\]
where $\kappa_1>0$ and $K_0$ depend only on $\epsilon$.
\end{lemma}

\begin{proof}
Put $F_Z(j)=H(\one_{Z>j}\mid L_Z)$ and let $F$ be the sum of the
four functions. Each is nonincreasing, since
conditional tail probabilities are at most $1/2$ and $b$ is increasing
on $[0,1/2]$. Also $b(p)\ge p$ on this interval by concavity, so
\[
 q(j):=\Prob(|X|>j)+\Prob(|Y|>j)\le F(j)\le4\log2.
\]
We first prove that, for sufficiently small $\theta>0$ depending
only on $\epsilon$,
\begin{equation}\label{contraction}
 q(r)\le\theta,\quad 0\le r\le\theta R
 \quad\Longrightarrow\quad F(4R)\le F(R)/8
\end{equation}
for integers $r,R\ge0$. The point is that the sum almost reveals
whether a summand crosses a large threshold if the other summand
is usually small.

Take $(Z,V)$ equal to $(X,Y),(-X,-Y),(Y,X)$ or $(-Y,-X)$.
For $R>0$ draw $J$ uniformly from the integers in $[2R,3R)$,
independently of everything else. Predict $B=\one_{Z>J}$ by
$A=\one_{Z+V>J}$. By \eqref{tails} and monotonicity,
\[
 \epsilon F_Z(4R)\le H(B\mid W,J)\le H(B\mid A,L_Z).
\]
Fix a value of $L_Z$, and put $p=\Prob(Z>R\mid L_Z)$,
$w=\Prob(V>R)\le\theta$. The false negative probability is at most
$2\theta p$. Indeed $Z>R$ is necessary, and when $V\ge-r$ at most
$r$ of the $R$ thresholds can be crossed. The other case costs
at most $p\Prob(V<-r)$ by independence. Similarly the false positive
probability is at most $2\theta p+w$, since for $Z\le R$ a false
positive requires $V>R$. True positives have probability at most $p$.

For this label, the contribution from $A=0$ to the conditional entropy
is bounded by the entropy of the false negative indicator, hence by
$b(2\theta p)$. For $A=1$, the two masses $a,d$ contribute
$a\log(1+d/a)+d\log(1+a/d)\le2\sqrt{ad}$, using
$\log(1+x)\le\sqrt{x}$ for $x\ge0$ and continuity at zero.
Thus the total is at most
\begin{equation}\label{uniform}
 b(2\theta p)+2\sqrt{p(2\theta p+w)}
       \le o_{\theta\to0}(1)\bigl(b(p)+w\bigr)
\end{equation}
uniformly in $p,w$. To check this, use $b(x)\le x\log(e/x)$ and
$b(p)\ge\max\{p,p\log(1/p)\}$. If $p\le\sqrt\theta$, then
$2\sqrt{pw}\le(b(p)+w)/\sqrt{\tfrac12\log(1/\theta)}$.
Otherwise $\sqrt{pw}\le\theta^{1/4}p$.

Average over labels and sum over the four signed pairs. The four
$w$'s sum to $q(R)\le F(R)$, proving \eqref{contraction} for small
enough $\theta$. When $R=0$, take $J=0$. False negatives then have
probability at most $p\Prob(V<0)\le\theta p$ and false positives at
most $w$, so the same proof applies.

If $q(0)\le\theta$, \eqref{contraction} forces $F(0)=0$.
Otherwise let $r$ be the least integer with $q(r)\le\theta$ and
set $R_0=\lceil r/\theta\rceil$. Iterating \eqref{contraction} and
grouping magnitudes between successive powers of four gives
\[
 \E(|X|+|Y|)
 \le 2R_0+\sum_{j\ge0}4^{j+1}R_0\,q(4^jR_0)
 \ll R_0\sum_{j\ge0}2^{-j}\ll_\epsilon r.
\]

Finally $q(r-1)>\theta$, so some signed $Z$ satisfies
$\Prob(Z\ge r)>\theta/4$. For $0\le j<r$, put $B=\one_{Z>j}$.
Given $B'$, the bit $B$ is determined by whether the two disagree.
By \eqref{tails} and conditional independence,
\[
 \epsilon\theta/4 < H(B\mid W)=H(B\mid B',W)\le b(\Prob(B\ne B')).
\]
Thus $Z,Z'$ cross each threshold with probability at least $2d$ for some
$d>0$ depending only on $\epsilon$. The expected number crossed
is at least $2dr$, and the number is at most $\min(r,|Z-Z'|)$.
Hence $2dr\le dr+r\Prob(|Z-Z'|\ge dr)$.
Since $|Z-Z'|=|Y-Y'|$, taking $\Delta=\lceil dr\rceil$ proves the lemma.
\end{proof}

\section{Refinement}\label{stable-section}

For the remainder of the proof suppose that the sets in
Theorem~\ref{three} satisfy
\begin{equation}\label{failure}
           |A+B|\le |A||B|N^{-\eta},\qquad
           |AC|\le |A||C|N^{-\eta}.
\end{equation}
We shall reveal information about the summands and factors as long
as this costs little of the uncertainty about the representations.
Fix $\epsilon>0$ small in terms of $\eta$, take $\kappa$ from
Lemma~\ref{rare-collisions} for this $\epsilon$, and let $R\ge2$
be an integer. The choice of $R$ will be made at the end.

Fix a finite nonempty set $P$ of primes containing all prime
divisors of elements of $A\cup C$. For a vector $n=(n_q)_{q\in P}$
of nonnegative integers put
\[
                 r_n(x)=(x\bmod q^{n_q})_{q\in P}.
\]
A \emph{state} consists of a nonempty set $A'\subseteq A$, a
precision vector $n$, and labels $\lambda(a),\mu(c)$ specifying
partitions of $A',C$, respectively.

We need to keep track of the information common to two observations
of $(a,c)$. The first gives the product and the label of $c$.
The second gives the residues of $a$ and the exact value of $c$.
Write $Q=Q(a,c)$ for the finest label determined by each of
\begin{equation}\label{compatible}
                      (ac,\mu(c)),\qquad (r_n(a),c).
\end{equation}
Concretely, join two pairs in $A'\times C$ if either observation
agrees, and take $Q$ to be the connected component. A function of
both observations separately is constant along every edge and hence
is determined by $Q$. In particular $Q$ determines $\mu(c)$.

In a state take $a,b,c$ independently and uniformly in $A',B,C$.
We measure the ambiguity of the two representations by
\begin{equation}\label{phi}
 \Phi=H(a\mid a+b,r_n(a))+H(c\mid ac,\lambda(a),\mu(c)).
\end{equation}
To control the total loss of ambiguity we also keep track of
\begin{equation}\label{psi}
 \begin{split}
 \Psi={}&H(a\mid r_n(a))+H(b\mid r_n(b))\\
        &+H(a\mid\lambda(a))+H(c\mid\mu(c))+H(ac\mid Q).
 \end{split}
\end{equation}
In particular $0\le\Psi\le6\log N$.

A refinement partitions $A'$ into one or two nonempty pieces.
On each piece we may raise precisions and refine $\lambda,\mu$.
The new $Q$ then refines the old one, since edges can only be removed.
Write $\Delta\Phi,\Delta\Psi$ for
the old values minus the averages of the new ones, weighted by
the relative sizes of the pieces. Both differences are nonnegative,
since passing to a piece amounts to conditioning on its label and
all subsequent changes supply further information.

Call a refinement \emph{cheap} if
\begin{equation}\label{cheap}
                         \Delta\Phi\le\epsilon\Delta\Psi
\end{equation}
and either $\Delta\Psi>0$ or the only change is to increase one
$n_q$ by one. The latter provision allows us to pass over a digit
that carries no information.

The sum and product fibers are the fibers of the respective maps
\[
 (a,b)\longmapsto (a+b,r_n(a)),\qquad
 (a,c)\longmapsto (ac,\lambda(a),\mu(c)).
\]
Call $a$ \emph{bad} if at least half of its choices of $c$ lie in
product fibers of size below $R$. A state is \emph{stable} if it
admits no cheap refinement, $r_n$ fails to be injective on $A'$,
and the proportion of bad elements in $A'$ is less than $\kappa/2$.

\begin{lemma}\label{stable-exists}
For $\epsilon$ sufficiently small in terms of $\eta$ and $N$
sufficiently large in terms of $\eta,R$ and the chosen $\epsilon$,
a stable state exists.
\end{lemma}

\begin{proof}
Start with $A'=A$, all labels constant and $n_q=0$ for every $q$.
Stop on any piece where $r_n$ is injective or at least half the pairs
$(a,c)$ belong to product fibers of size below $R$. Otherwise make
a cheap refinement if possible. If none is possible and the state
is stable, stop. In the remaining case split off all the bad elements,
stop on this piece and continue on the complement. The complement is
nonempty by the stopping rule. Restriction can only shrink product
fibers, so at least half the pairs on the piece split off belong to
fibers of size below $R$.

This procedure terminates. Along any branch, $A'$ can shrink only
finitely often. While $A'$ is fixed, its labels and those of $C$ can be strictly
refined only finitely often. Until $r_n$ is injective,
each $n_q$ is bounded above by the largest $v_q(a-a')$ for distinct
$a,a'\in A$. Thus the precisions can increase only finitely often
as well. Every step makes at least one of these changes.

Weight each state by $|A'|/|A|$. The weighted drops in $\Psi$
telescope, so the cheap steps together cost at most
$6\epsilon\log N$ in $\Phi$. Splitting off the bad elements costs
at most $2\log 2$ before weighting, since the splitting bit can
reduce each entropy in \eqref{phi} by at most $\log 2$. At least
a $\kappa/2$ fraction of the weight of such a state is stopped in
that split. These stopped pieces are disjoint. Consequently
\begin{equation}\label{total-refinement-loss}
 \Phi_{\rm initial}-\E\Phi_{\rm final}
 \le 6\epsilon\log N+4(\log 2)/\kappa.
\end{equation}

For a uniform pair either summand determines the other given
the sum, and the same holds for the positive factors of a product.
Thus each entropy in \eqref{phi} equals the expected logarithm
of the corresponding fiber size. On a uniform triple in $A\times B
\times C$, compare each initial fiber with the final fiber on the
piece containing $a$. Both can only shrink. The left side of
\eqref{total-refinement-loss} is the expected sum of the logarithms
of the two ratios of initial to final sizes.

By \eqref{failure} the probability that the initial sum fiber has
size below $N^{\eta/2}$ is at most
\[
           \frac{|A+B|N^{\eta/2}}{|A||B|}\le N^{-\eta/2},
\]
and the same bound holds for the initial product fiber. If no final
state were stable, then on every final piece either every sum fiber
would be a singleton or at least half the pairs would lie in product
fibers of size below $R$. With probability at least
$1/2-2N^{-\eta/2}$, some fiber would therefore shrink from size at
least $N^{\eta/2}$ to size at most $R$. For large $N$ this gives
\[
 \Phi_{\rm initial}-\E\Phi_{\rm final}
 \ge \bigl(1/2-2N^{-\eta/2}\bigr)\log\bigl(N^{\eta/2}/R\bigr).
\]
After division by $\log N$ the right side tends to $\eta/4$.
This contradicts \eqref{total-refinement-loss} for sufficiently
small fixed $\epsilon$.
\end{proof}

\section{From product fibers to congruences}\label{local-section}

Take a stable state as in Lemma~\ref{stable-exists}. For a prime
$q$ write $v_q$ for the additive valuation, so $v_q(q)=1$ and
$v_q(0)=+\infty$.
Write
\[
           V=(a+b,r_n(a)),\qquad T=(ac,\lambda(a),\mu(c)),
\]
and write $s(T)$ for the size of the product fiber. We shall resample
pairs conditionally on $V$ or on $T$. We first draw the output with
its induced distribution, then draw two independent pairs given this
output. Each pair separately has its original law.
Write $r_{q,j}(x)=x\bmod q^j$.

\begin{lemma}\label{entropy-predictor}
If $H(Z\mid D)\le B$ and an event $E$ has probability at least
$\tau>0$, there is a function $f$ with
$\Prob(E,\ Z=f(D))\ge\tau\exp(-B/\tau)$.
\end{lemma}
\begin{proof}
Under the law conditioned on $E$, the entropy of $Z$ given $D$ is
at most $B/\Prob(E)$, by conditioning on the indicator of $E$.
Choose a most likely value for each $D$ under this law. Since a
law of entropy $h$ has an atom of mass at least $e^{-h}$, Jensen's
inequality gives the result.
\end{proof}

\subsection{Two consequences of stability}

Fix $q\in P$. For two pairs $(a,b),(a',b')$ sampled given $V$, we claim
\begin{equation}\label{separation}
                  \Prob(v_q(a'-a)=n_q)>\kappa .
\end{equation}
Indeed, take $X=r_{q,n_q+1}(a)$ and $Y=r_{q,n_q+1}(b)$ in
the additive group modulo $q^{n_q+1}$. The output $V$ determines
the labels $r_n(a),r_n(b)$ and the sum $X+Y$. Raising $n_q$ by one gives
\[
 \Delta\Phi=H(X\mid V),\qquad
 \Delta\Psi\ge H(X\mid r_n(a))+H(Y\mid r_n(b)).
\]
If $\Prob(X\ne X')\le\kappa$, Lemma~\ref{rare-collisions} makes
this a cheap refinement even if $\Delta\Psi=0$. Since the old
residues agree, this proves \eqref{separation}.

For product fibers we can test any bit $D(a)$ by appending it to
$\lambda$. Since $T,c$ determine $a$, the drops are
$\Delta\Phi=H(D\mid T)$ and $\Delta\Psi=H(D\mid\lambda)$.
Appending a bit $D(c)$ to $\mu$ gives $\Delta\Phi=H(D\mid T)$
and $\Delta\Psi\ge H(D\mid\mu)$, since $Q$ may also be refined. If the within-class entropy of the bit
is positive, the drop in $\Psi$ is strict. Stability therefore
forces each bit to retain at least an $\epsilon$ fraction of its
within-class entropy when $T$ is known.

Let $S$ consist of the $q\in P$ for which $v_q(a)$ varies in some
$\lambda$-class or $v_q(c)$ varies in some $\mu$-class. For $q\in S$
subtract from each valuation an integer median in its class.
The resulting variables are independent, and $T$ determines their
sum because $v_q(ac)=v_q(a)+v_q(c)$. The bit comparison just proved
gives \eqref{tails}, and at least one centered variable is nonzero
with positive probability. By Lemma~\ref{valuation-scale}, writing
$m_q(c)$ for the median in the class of $c$, we obtain an integer
$\Delta_q\ge1$ such that
\begin{equation}\label{local-scale}
 \E|v_q(c)-m_q(c)|\le K_0\Delta_q,\qquad
 \Prob\bigl(|v_q(c')-v_q(c)|\ge\Delta_q\bigr)\ge\kappa_1.
\end{equation}
Here $c,c'$ are sampled from the same product fiber given $T$.

\subsection{Recovering a congruence}

\begin{proposition}\label{congruence}
Put $t_q=\lceil\Delta_q/3\rceil$ for $q\in S$. There is a
$\delta>0$, depending only on $\epsilon$, such that for every $q\in S$,
\begin{equation}\label{local-collision}
 \Prob\bigl(s(T)\ge R,\ v_q(c'/c-1)\ge t_q\bigr)\ge\delta .
\end{equation}
\end{proposition}

The proof has two parts. A large gap between the valuations in a
product fiber makes extra digits of $a$ predictable. Stability then
forces the corresponding digits of $b$ to have bounded entropy.
Using two representations of a sum, we can recover digits of $c$.

\begin{proof}
Fix $q\in S$ and abbreviate $\Delta=\Delta_q$, $t=t_q$.
Round the valuation down to a multiple of $t$ by putting
\[
 e(c)=t\left\lfloor v_q(c)/t\right\rfloor,\qquad
 e(c)\le v_q(c)\le e(c)+t-1.
\]
There is a constant $L_0$ depending only on $\epsilon$ such that
$H(e(c)\mid\mu)\le L_0$. Indeed the integer
$J=e(c)/t-\lfloor m_q(c)/t\rfloor$ has
$\E|J|\le1+3K_0$ by \eqref{local-scale}, since $\Delta\le 3t$.
Apply \eqref{cross} with the distribution $2^{-|j|}/3$ to bound
$H(J)$. Given $\mu$, $J$ determines $e(c)$.

\smallskip
\noindent\emph{The cost of additional digits.}
For integers $j\ge0$ set
\[
 Z_j(a,c)=\bigl(e(c),r_{q,n_q+j+e(c)}(ac)\bigr),\qquad
 B_j=H(r_{q,n_q+j}(b)\mid r_n(b)).
\]
We claim
\begin{equation}\label{local-product-entropy}
                    H(Z_j\mid Q)\le (L_0+B_j)/\epsilon.
\end{equation}
Raise $n_q$ by $j$ and append $e$ to $\mu$. The new product
observation in \eqref{compatible} determines $Z_j$. So does the
new residue observation, since knowing $a$ modulo $q^{n_q+j}$ and
$c$ exactly determines $ac$ modulo $q^{n_q+j+e(c)}$. Thus the new
common label determines both $Q$ and $Z_j$.

Given $V$, the higher residues of $a$ and $b$ determine each
other, and $r_n(b)$ is known. The additive loss is at most $B_j$.
The product loss is $H(e\mid T)\le H(e\mid\mu)\le L_0$.
On the other hand,
\begin{align*}
 \Delta\Psi
 &\ge H(e\mid\mu)+H(ac\mid Q)-H(ac\mid Q,Z_j)\\
 &=H(e\mid\mu)+H(Z_j\mid Q)-H(e\mid Q,ac)
 \ge H(Z_j\mid Q).
\end{align*}
Indeed $Z_j$ and $e$ determine each other given $ac$, and $Q$
determines $\mu$. If $H(Z_j\mid Q)>0$, stability gives
\eqref{local-product-entropy}. Otherwise it is immediate.

\smallskip
\noindent\emph{Using a gap in the valuations.}
Let $g=2t-1$. Under product resampling, symmetry and
\eqref{local-scale} give the event
\[
             v_q(c')-v_q(c)\ge\Delta
\]
probability at least $\kappa_1/2$. The two pairs have the same
$Q$ by \eqref{compatible}, and $r_n(a),c$ determine it. As $B_0=0$,
\[
 H(Z_0(a',c')\mid r_n(a),c)\le H(Z_0\mid Q)\le L_0/\epsilon .
\]
By Lemma~\ref{entropy-predictor}, a function of $(r_n(a),c)$
predicts $Z_0(a',c')$ correctly on a subset of the gap event of
probability at least $\delta_1>0$ depending only on $\epsilon$.
On that event
\[
 e(c')\ge v_q(c)+\Delta-t+1\ge v_q(c)+g
\]
because $\Delta\ge3t-2$. Dividing the known residue of $a'c'=ac$
by $c$ therefore gives $r_{q,n_q+g}(a)$. In this division one
first cancels $q^{v_q(c)}$ and then inverts the remaining unit.

The prediction of this residue depends only on $(r_n(a),c)$,
whose distribution is the original product law. Averaging over $c$
and fixing one value gives a subset $A_1\subseteq A'$ of relative
size at least $\delta_1$ on which the higher residue of $a$ is
a function of $r_n(a)$. Split off $A_1$ and raise $n_q$ by $g$
on $A_1$, keeping $\lambda,\mu$ unchanged. The split costs at most
$2\log2$ in $\Phi$ and the new digits cost nothing further.
The drop in $\Psi$ is at least $\delta_1B_g$, since $b$ is
independent of the split. Stability and \eqref{local-product-entropy}
now imply
\begin{equation}\label{local-bounds}
 B_g\le \frac{2\log2}{\epsilon\delta_1},\qquad
 H(Z_g\mid Q)\ll_\epsilon 1 .
\end{equation}

\smallskip
\noindent\emph{Recovering the multiplier.}
Switch to the additive coupling $(a,b),(a',b')$ given $V$, and
take an independent uniform $c\in C$. The pairs share the old
$b$-residue, and $Q(a,c)=Q(a',c)$ by \eqref{compatible}. Thus for
\[
 \mathcal D=\bigl(Z_g(a,c),Z_g(a',c),
                r_{q,n_q+g}(b),r_{q,n_q+g}(b')\bigr)
\]
subadditivity and the two marginal laws give
\[
 H(\mathcal D\mid Q(a,c),r_n(b))\le2H(Z_g\mid Q)+2B_g\ll_\epsilon 1.
\]
By \eqref{separation} the event $v_q(a'-a)=n_q$ has probability
greater than $\kappa$. Removing bad first elements $a$ costs less
than $\kappa/2$. For each remaining $a$ more than half the choices
of $c$ give $s(T)\ge R$, where $T$ refers to $(a,c)$. Thus
\[
             \Prob(v_q(a'-a)=n_q,\ s(T)\ge R)\ge\kappa/4 .
\]
Lemma~\ref{entropy-predictor} gives a prediction of $\mathcal D$
from $(Q(a,c),r_n(b))$ correct on a subset of this event of
probability at least $\delta_2>0$ depending only on $\epsilon$.

On this event $d=b-b'=a'-a$ has valuation $n_q$. The data specify
$d$ modulo $q^{n_q+g}$ and $dc=a'c-ac$ modulo $q^{n_q+g+e(c)}$.
After removing $q^{n_q}$ we know a unit modulo $q^g$ and its
product with $c$ modulo $q^{g+e(c)}$. Since $q^{e(c)}\mid c$,
division uniquely recovers the label
\[
                 K_q(c)=\bigl(e(c),r_{q,g+e(c)}(c)\bigr).
\]
Indeed any two lifts of the unit differ by a multiple of $q^g$,
so multiplying their difference by $c$ gives zero modulo $q^{g+e(c)}$.

Define predictions arbitrarily for inconsistent data. Passing to the
first marginal and then fixing $b$ by averaging gives a function $f$
with
\[
             \Prob(s(T)\ge R,\ K_q(c)=f(Q))\ge\delta_2.
\]
Return to product resampling. Since $T$ determines $Q$, both
draws have the same probability $p(T)=\Prob(K_q(c)=f(Q)\mid T)$
of matching this prediction. By conditional independence and
Cauchy--Schwarz,
\[
 \Prob(s(T)\ge R,\ K_q(c)=K_q(c'))
 \ge\E[\one_{s(T)\ge R}p(T)^2]\ge\delta_2^2.
\]
Equal labels imply $v_q(c'/c-1)\ge g+e(c)-v_q(c)\ge g-t+1=t$.
This proves \eqref{local-collision} with $\delta=\delta_2^2$.
\end{proof}

\section{Averaging over a product fiber}\label{extract}

\begin{proof}[Proof of Theorem~\ref{three}]
Suppose \eqref{failure} holds for arbitrarily large $N$. Fix
$\epsilon$ by Lemma~\ref{stable-exists}. For any $R\ge2$ we can
then take $N$ large enough to obtain a stable state. The constants
in \eqref{local-scale} and \eqref{local-collision} depend only on
$\epsilon$.

Draw $(a,c),(a',c')$ independently given the product output $T$,
and put $u=c'/c$. In each product fiber the value of $c$ determines
$a$. Hence $c,c'$ are conditionally independent uniform choices
from a set of $s(T)$ distinct integers. Outside $S$ their valuations
agree by the definition of $S$ and their common label $\mu$.
In particular $S$ is nonempty. Otherwise unique factorization would
force all product fibers to be singletons, contradicting stability.

Set
\[
             D=\prod_{q\in S}q^{t_q},\qquad W=\log D.
\]
Thus $u$ is supported on the primes of $D$. Write $u=x/y$ in lowest
terms. If $v_q(u-1)\ge t_q$, then $q\nmid y$ and $q^{t_q}\mid x-y$.
By Proposition~\ref{congruence},
\begin{equation}\label{lower}
 \begin{aligned}
 \E[\one_{s(T)\ge R}G_D(u)]
 &\ge \sum_{q\in S}t_q\log q\,
      \Prob\bigl(s(T)\ge R,\ v_q(u-1)\ge t_q\bigr)\\
 &\ge \delta W.
 \end{aligned}
\end{equation}
This sum of probabilities allows a different set of successful
pairs at each prime.

On the other hand, $c,c'$ have the same center $m_q(c)=m_q(c')$
at each $q\in S$. By the triangle inequality and \eqref{local-scale},
\[
 \E|v_q(u)|\le2K_0\Delta_q\le6K_0t_q.
\]
Consequently
\begin{equation}\label{meanheight}
 \E h(u)\le \E\log(xy)
   =\sum_{q\in S}\E|v_q(u)|\log q\le6K_0W .
\end{equation}

Fix $k\ge2$. Given $T$ and $c$ with $s(T)\ge R$, the ratio $u$
is uniform on $s(T)$ distinct values. At most $C_k$ of these
can violate \eqref{exception}, and even there $G_D(u)\le W$.
Averaging first over $c'$ and then over $T,c$ gives
\[
 \E[\one_{s(T)\ge R}G_D(u)]
 \le \frac{W+\E h(u)}{k}+\frac{C_k}{R}W.
\]
Comparing with \eqref{lower} and \eqref{meanheight} and dividing
by $W>0$ yields
\[
                    \delta\le\frac{1+6K_0}{k}+\frac{C_k}{R}.
\]
Choose $k$ large enough that the first term is less than
$\delta/2$, then $R$ large enough that the second is less than
$\delta/2$. This contradiction proves Theorem~\ref{three} and
completes the proof of Theorem~\ref{main}.
\end{proof}

\end{document}